\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Decidable quadratics and universal plane cubics over localised number rings},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Decidable quadratics and universal plane cubics over localised number rings}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each number field we construct a recursive localisation
where every quadratic equation is decidable and one family
of plane cubics represents every computably enumerable
predicate with a unique pair of witnesses at each true input.
The ring adds no denominators in any proper subfield.
We impose congruences on three prime elements and sieve
the quotient of two units to preserve exact counts.
We then insert individual primes of prescribed Frobenius
class without creating any new cubic point.
Transferring denominators of binary norms between primes
of the same ray class and computing a local sign in rank
three allow us to prescribe two ordered computably enumerable
Turing degrees for the quadratic problems on the same ring.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Can one prescribe the number of points of a plane cubic over
a recursive ring and still decide every quadratic equation
over that ring? A decision procedure restricted to equations
with finitely many solutions would only give a lower bound
for finite-fold representations. We control the full
quadratic problem, allowing infinite solution sets and an
unbounded number of unknowns.

\subsection{Background}
Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
established the Diophantine representation theorem over
the integers. Koymans and Pagano~\cite{KP22} treat
undecidability for infinite finitely generated rings
over \(\Z\). Burungale and Bhargava~\cite{BB22} address
definability over whole number fields and a uniform
definition on subrings in the presence of a real embedding.
Sun and Xie~\cite{SX} give bounds with four nonnegative
or five unrestricted integer unknowns. Our rings have
infinitely many inverted prime ideals, and our witness
degree refers to the degree after fixing the arguments.
We make no improvement to the bound on the number of
ordinary integer unknowns.

The earlier cubic construction in~\cite[Sections 198--199]{Full56}
used prescribed integer arguments and an additional height
input for polynomial distances. Here the distance has many
factors. A large power of the whole distance divides
\(x-1\), so the height of the ratio of the units accounts
for most of the height of the point. This allows a bounded
number of primes in the determinant argument of Zhang and
Pasten~\cite{ZRad36,Pasten36}, even though the distance itself
can have many prime factors. Kai's prime elements theorem
\cite{Kai88} supplies the simultaneous prime values.
For pairing the free arguments we use the product formula
and cyclotomic factors. Compare the power sums in
\href{https://doi.org/10.1016/j.tcs.2026.116158}{Hirvensalo's
work on polynomial injections} and the conditional
construction over number fields of Poonen~\cite{Poonen67}.

Colliot-Th\'el\`ene and Xu~\cite{CTX} distinguish the
representation problems in codimensions two and at least
three. We use their integral approximation theorem in the
latter range and the quaternion norm and approximation
results described by Voight~\cite{Voight} for the ternary
case. In rank two it is essential to move denominators
while preserving the actual norm, including its unit factor.
Ray class reciprocity~\cite{MilneCFT} supplies both the
congruences and a finite description of the relevant
Frobenius conditions.

\subsection{Main result}
\begin{definition}
A recursive support is a decidable set \(S\) of nonzero
prime ideals of a number field \(K\). Its ring \(B_S\)
consists of the elements of \(K\) integral away from \(S\).
Witness degree means total degree after specialising
the inputs. The rank of an affine quadratic equation is
the rank over \(K\) of its homogeneous quadratic part.
\end{definition}
\begin{restated}{th:threshold89}
For every number field there is a recursive support on
which a two-witness cubic represents all computably
enumerable predicates with exact counts. The rank-two and
rank-three decision problems can simultaneously have
any prescribed computably enumerable Turing degrees
\(\mathbf a,\mathbf b\) with \(\mathbf b\le_T\mathbf a\).
All other quadratic ranks are jointly decidable.
\end{restated}

Take \(U\) to be the halting set and \(V_0=\varnothing\)
in that theorem. Then \(\deg_T(U\oplus V_0)=\mathbf0'\),
while every disjunction of queries to \(V_0\) evaluates
to false unless it contains a true constant. This gives
an undecidable split binary family with decidable rank
three. Taking both sets empty gives the sharp degree
threshold in Corollary~\ref{cor:minimum89}.
For the local sign, \(4^2+1=17\) is a nonsquare modulo
\(401\), and \(2(1+235)\equiv71\) has the same character.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large]
 \text{three prime elements}\arrow[r]&
       \text{one prescribed solution}\arrow[d]\\
 \text{one auxiliary prime}\arrow[r]&
       \text{no additional solutions}
\end{tikzcd}
\caption{A request adds one cubic solution. An auxiliary
prime preserves the entire list present at that step.}
\label{fig:units89}
\end{figure}
Figure~\ref{fig:units89} distinguishes the two additions.
The first is developed through Theorem~\ref{th:cubic88}.
The second is Lemma~\ref{lem:oneprime89}. The fixed-support
height estimates make the two searches effective without
requiring an effective error term in the prime estimates.

\section{A single pairing polynomial for fields of bounded degree}
\label{subsec:cyclopair87}

At a complex embedding the two summands in a power sum can
nearly cancel. We choose the exponent so that the sum has
more cyclotomic factors than there are archimedean places.
One factor then avoids cancellation at every such place.
We use this observation first on each input pair and then
on the difference of the two output powers. The estimates
are elementary and give explicit exponents.

\begin{theorem}\label{th:cyclopair87}
Fix an integer \(n\ge1\). Let \(b\) be odd and positive with
more than \(n\) positive divisors, for instance \(b=3^n\).
Let \(\ell>1\) be odd with all prime factors greater than
\(\max(3,n+1)\). Require
\begin{equation}\label{eq:reserve87}
  \sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j)\ge6b
  \quad\text{whenever }1\in J\subseteq\{j:j\mid\ell\},
                    \quad |J|\le n+1 .
\end{equation}
Take \(A:=2^a>n\) and \(m:=Ab\), with
\[
                 A\ge16\log_2(4b\ell).
\]
For every number field \(K\) of degree at most \(n\), let
\(\mathcal S_K\) consist of the prime ideals \(\mathfrak p\)
not over three for which \(Q:=N\mathfrak p\) satisfies
\begin{equation}\label{eq:psupport87}
        \nu_2(Q-1)\le a,\qquad \gcd(\ell,Q(Q-1))=1.
\end{equation}
The integer polynomial
\[
  F(x,y):=\big((1+3x)^m+(1+3y)^m\big)^\ell+(1+3y)^m
\]
is injective on \(\mathcal O_{K,S}^2\) for every
\(S\subseteq\mathcal S_K\), including infinite subsets.
Here \(\mathcal O_{K,S}\) consists of elements integral
outside \(S\).

The natural density of \(\mathcal S_K\) among prime ideals is
at least
\begin{equation}\label{eq:idealdens87}
                 1-\frac nA-\sum_{q\mid\ell}\frac n{q-1},
\end{equation}
where \(q\) runs over primes. There is also one set of
rational primes, independent of \(K\), of natural density
at least
\begin{equation}\label{eq:ratdens87}
          1-\frac{2n}A-\sum_{q\mid\ell}\frac{n(n+1)}{2(q-1)}
\end{equation}
such that every prime above this set belongs to
\(\mathcal S_K\) in each of the fields. Both lower bounds
can be made arbitrarily close to one.
\end{theorem}

\begin{proof}
Write \(d:=[K:\Q]\), \(V:=S\cup V_\infty\). At a finite
place use the absolute value
\( |t|_{\mathfrak p}:=(N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(t)/d}\).
At an infinite place \(w\) take the usual modulus in the
chosen embedding raised to \(\omega_w:=[K_w:\mathbb R]/d\).
Thus \(\sum_{w\mid\infty}\omega_w=1\), and the product
formula gives
\[
          \prod_{w\in V}|t|_w\ge1
                \qquad (0\ne t\in\mathcal O_{K,S}).
\]
In every product below all but finitely many finite factors
equal one, since the elements under consideration are fixed
and nonzero.

Suppose two pairs have the same image. For \(i=1,2\) put
\[
    u_i:=1+3x_i,\qquad v_i:=1+3y_i,\qquad
    W_i:=u_i^m+v_i^m .
\]
All \(u_i,v_i\) are nonzero since they are one modulo three
at every prime over three. A root of \(Z^m=-1\) has order
divisible by \(2^{a+1}\), so its degree is at least
\(2^a>n\). Thus both \(W_i\) are nonzero. Also \(K\)
contains no nontrivial \(\ell\)-th root of unity, since
\(q-1>n\) for every prime \(q\mid\ell\).

If \(W_1^\ell=W_2^\ell\), it follows that \(W_1=W_2\), then
\(v_1^m=v_2^m\) and \(u_1^m=u_2^m\). Both ratios are roots
of unity congruent to one modulo \(3\mathcal O_K\), by
integrality of the roots of unity and the congruences at all
primes over three. For a nontrivial such root \(\xi\), the
absolute norm of \(1-\xi\) would be at least \(3^d\) and at
most \(2^d\). Thus the pairs coincide. This also handles
\(3\mid m\), without any separability assumption modulo three.

Assume henceforth that
\begin{equation}\label{eq:collision87}
            0\ne W_1^\ell-W_2^\ell=v_2^m-v_1^m.
\end{equation}
Write
\[
 \begin{aligned}
   h_{iw}&:=\max(|u_i|_w,|v_i|_w),&
          H_i&:=\prod_{w\in V}h_{iw},\\
   h_w&:=\max(h_{1w},h_{2w}),& H&:=\prod_{w\in V}h_w,\\
   M_w&:=\max(|W_1|_w,|W_2|_w),& M&:=\prod_{w\in V}M_w .
 \end{aligned}
\]
These products are at least one. Moreover \(v_2-v_1\)
is a nonzero element of \(3\mathcal O_{K,S}\). The product
formula and the triangle inequality give
\begin{equation}\label{eq:lowerpair87}
                3\le\prod_{w\in V}|v_2-v_1|_w\le2H .
\end{equation}
For \(h_w=h_{iw}\) we have \(M_w\ge |W_i|_w\). The other
pair, indexed by \(i'\), satisfies
\(|W_{i'}|_w\le c_w h_{i'w}^m\) with \(c_w=1\) at finite
places and \(c_w=2^{\omega_w}\) otherwise. Hence
\[
 \frac{M_w}{h_w^m}
 \ \ge\ \frac{|W_1 W_2|_w}{c_w(h_{1w}h_{2w})^m}.
\]
Taking products gives
\begin{equation}\label{eq:combinepair87}
                   H^m\le 2M(H_1 H_2)^m.
\end{equation}

We next bound \(H_i\) for each \(i\). Write
\(\Phi_j(X,Y):=Y^{\varphi(j)}\Phi_j(X/Y)\) for the
homogeneous cyclotomic polynomial. We have
\[
            W_i=\prod_{j\mid b}\Phi_{2j}(u_i^A,v_i^A).
\]
At each infinite place choose a root of \(Z^b=-1\) nearest
to the quotient of the smaller of \(u_i^A,v_i^A\) in modulus
by the larger, with arbitrary choices in ties. There are
more available orders \(2j\) than places. Fix one order
\(2j\) never chosen for this pair, put \(e:=\varphi(2j)\)
and \(C_i:=\Phi_{2j}(u_i^A,v_i^A)\).
Distinct roots have distance at least
\(2\sin(\pi/b)\ge4/b\), so the quotient is at distance at
least \(2/b\) from every root of order \(2j\). Inversion
preserves the order of a root. Factoring the larger entry
out of each linear form therefore gives
\[
          |C_i|_w\ge b^{-e\omega_w} h_{iw}^{Ae}
                        \qquad(w\mid\infty).
\]

At an odd prime in \(S\), normalise the two entries
\(u_i,v_i\) by dividing by the one of larger absolute value.
Their \(m\)-th powers cannot sum to zero in the residue
field. Indeed a solution would give an element of order
divisible by \(2^{a+1}\), contrary to \eqref{eq:psupport87}.
Every homogeneous factor then has unit value after this
normalisation.
At a dyadic prime let \(e_0:=\operatorname{ord}_{\mathfrak p}2\).
If the normalised sum vanishes in the residue field, the
normalised quotient \(t\) satisfies \(t^b\equiv1\bmod\mathfrak p\)
since the \(A\)-th power is a field automorphism there.
Repeated squaring gives
\[
       \operatorname{ord}_{\mathfrak p}(t^{Ab}-1)
          \ge\min(A,e_0+1)=e_0+1.
\]
Indeed a positive order \(j_0\) of \(z-1\) increases to at
least \(\min(2j_0,j_0+e_0)\) for \(z^2-1\), and
\(A>n\ge e_0\). Thus \(t^{Ab}+1\) has order exactly \(e_0\).
Every normalised factor is integral, so each has order at
most \(e_0\). The dyadic loss over all places is at most
a factor of two. Since \(W_i/C_i\) is a nonzero \(S\)-integer,
we conclude that
\[
 M\ge\prod_{w\in V}|W_i|_w\ge\prod_{w\in V}|C_i|_w
       \ge \frac{H_i^{Ae}}{2b^e},
       \qquad H_i^A\le 2bM .
\]
Combining this with \eqref{eq:combinepair87} gives
\begin{equation}\label{eq:innerpair87}
              H^A\le(2M)^{1/b}(2bM)^2\le8b^2M^3 .
\end{equation}

Finally, at each infinite place choose an \(\ell\)-th
root of unity nearest to the quotient of the smaller of
\(W_1,W_2\) in modulus by the larger. Let \(J\) consist of
the orders chosen, together with one. Set
\[
  R:=\sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j),
  \qquad
  C:=\prod_{\substack{j\mid\ell\\j\notin J}}\Phi_j(W_1,W_2).
\]
The same distance estimate gives
\(|C|_w\ge\ell^{-R\omega_w} M_w^R\) at infinity. At finite
places in \(S\) the absolute value is exactly \(M_w^R\).
Indeed the only possible residue root of \(Z^\ell=1\) is
one, and it is simple by \eqref{eq:psupport87}. Its factor
has already been omitted from \(C\). The complementary
product is a nonzero \(S\)-integer by \eqref{eq:collision87}.
Consequently
\[
        (M/\ell)^R
       \le\prod_{w\in V}|W_1^\ell-W_2^\ell|_w
       \le 2H^m .
\]
Using \eqref{eq:innerpair87} and \(R\ge6b\) gives
\[
        H^{A/2}\le H^{A-3m/R}
           \le 8b^2\ell^3\,2^{3/R}
           \le(4b\ell)^3 .
\]
Thus \(H\le2^{3/8}<3/2\), contradicting
\eqref{eq:lowerpair87}. The proof uses the actual
coordinates, so no finiteness or effectivity assertion
about points of bounded projective height is needed.

For the density assertions we use the Chebotarev density
theorem in its natural density form, for instance
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}
{Lagarias and Odlyzko, \emph{Effective Versions of the
Chebotarev Density Theorem}, (1.1)}.
Up to finitely many primes, \(Q\equiv1\bmod t\) means
complete splitting in \(K(\zeta_t)/K\), of degree at least
\(\varphi(t)/n\). Taking \(t=2^{a+1}\) and the distinct
primes dividing \(\ell\) gives \eqref{eq:idealdens87}.
The set has a natural density by applying the same theorem
to the compositum.

For the common rational set omit the primes dividing
\(6\ell\) and all primes \(p\) with
\(p^f\equiv1\bmod t\) for some such \(t\) and \(1\le f\le n\).
Every residue degree is at most \(n\). Modulo a prime \(q\)
dividing \(\ell\), at most \(\sum_{f=1}^n f=n(n+1)/2\)
unit classes are lost. Modulo \(2^{a+1}\) the order is a
power of two and hence divides \(2^{\lfloor\log_2 n\rfloor}\)
if it is at most \(n\). The unit group is the product of a
group of order two and a cyclic group, so at most \(2n\)
classes are lost. Prime densities in arithmetic progressions
give \eqref{eq:ratdens87}.

To realise the hypotheses, choose a prime
\(q>\max(6b+1,n+1)\) and put \(\ell=q^{n+1}\).
At least one positive power of \(q\) is missing from \(J\),
contributing at least \(q-1\) to the sum in
\eqref{eq:reserve87}. The product of \(n+1\) distinct primes
above the same bound also works. All these primes can be
taken arbitrarily large and outside any prescribed finite
set. Then \(a\) can be taken arbitrarily large. This proves
both assertions on approximation to density one.
\end{proof}

For example, take \(n=2\), \(b=9\), \(\ell=59^3=205379\),
and \(A=512\). The three nontrivial divisors of \(\ell\)
have totients at least \(58>54\), and \(4b\ell<2^{23}\).
Thus the same polynomial with \(m=4608\) works in all
quadratic fields. The common rational support has density
at least \(1-4/512-3/58>0.94\).

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the absolute values of Theorem~\ref{th:cyclopair87},
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\section[Two witnesses without rational denominators]{Two witnesses with no new denominators in proper subfields}
\label{sec:units88}

We now change which primes we invert. At a rational prime
we use just one prime ideal of residue degree one. This
allows the variable selecting a computation to range over
the whole number field. In particular it need no longer be
rational. We use Kai's theorem on prime elements in linear
patterns~\cite[Theorem 1.1]{Kai88}.

\begin{definition}\label{def:thin88}
For a number field \(K\) and a set \(S\) of nonzero prime
ideals put
\[
 B_S=\{u\in K:\operatorname{ord}_{\mathfrak p}u\ge0
                           \text{ for every }\mathfrak p\notin S\}.
\]
A program takes its arguments in \(K\) as tuples of rational
coordinates in an integral basis. Write \(W_i(\mathbf t)\)
for the set of distinct natural numbers it prints.
\end{definition}

\begin{theorem}\label{th:units88}
For every number field \(K\) and every computable nondecreasing
unbounded \(b:\mathbb N\to\mathbb N\) there is an infinite
recursive set \(S\) of principal prime ideals of degree one
over distinct unramified rational primes, with
\[
  \#\{\mathfrak p\in S:N\mathfrak p\le X\}\le b(\lfloor X\rfloor)
   \quad(X\ge1),\qquad
  \sum_{\mathfrak p\in S}(N\mathfrak p)^{-\epsilon}<\infty
                       \quad(\epsilon>0).
\]
Write \(B=B_S\). Then \(B\cap L=\mathcal O_L\) for every
proper subfield \(L\) of \(K\). For \(k\ge2\) there is
one integer polynomial \(P_k(c,Z_1,\ldots,Z_{k-1},V)\)
of degree \(2k\) in the witnesses and linear in \(V\).
For every program \(i\) and arity \(r\ge1\) one can compute an
integer polynomial \(J_{i,r}\) such that for all
\(\mathbf t\in B^r\),
\begin{equation}\label{eq:count88}
 \#\{(\mathbf Z,V)\in B^k:
         P_k(J_{i,r}(\mathbf t),\mathbf Z,V)=0\}
                 =\#W_i(\mathbf t).
\end{equation}
The polynomials may be chosen independently of \(b\).
Each fibre at \(c\in B\) is smooth, geometrically integral and rational,
and admits no nonconstant morphism from the affine line over
an algebraic closure. Every infinite subset of its \(B\)-points
is Zariski dense.
\end{theorem}

\begin{example}\label{ex:units88}
Let \(K=\Q(\mathrm i)\), with \(\mathrm i^2=-1\).
The factorisation \(13=(3+2\mathrm i)(3-2\mathrm i)\)
illustrates the choice at a split prime. Inverting the first
factor gives \((3-2\mathrm i)/13\), but \(1/13\) has
valuation \(-1\) at the other factor. The example illustrates
the valuation argument only. The construction will start
above a much larger cutoff. On its ring \(B\), the program
accepting just \(a+b\mathrm i\) with \(a,b\in\Z\) and
\(b=2a\) can print \(0,1,1\) on acceptance. The quartic
then has two solutions at \(3+6\mathrm i\) and none at
\(3-6\mathrm i\), although its coefficients are integers.
Conjugation does not preserve \(B\).
\end{example}

\subsection{Two unit conditions}

The role of the next lemma is to keep the witness degree
independent of \([K:\Q]\). With many translates we could use
Lemma~\ref{lem:heights88} directly. With just two, an
archimedean estimate replaces the choice of a translate.

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\paragraph{Choice of residue classes.}
Write \(d=[K:\Q]\). Use Theorem~\ref{th:cyclopair87}
with \(n=d\) and outer exponent \(\ell\) a sufficiently
high power of one prime \(l>\max(3,d+1)\). This meets
\eqref{eq:reserve87} by leaving at least one sufficiently
large divisor after the allowed deletions.
Take its inner exponent parameter \(a\) at least
\(2+v_2(d)\). Choose distinct primes \(q\ge5\) and
\(\beta\equiv1\bmod4\) away from \(2,3,l\) and the
discriminant of \(K\). Put
\[
   \Delta=2^{a+1}3lq\beta,\qquad
   D>d(d+1),\qquad D\equiv0\bmod\#(\mathcal O_K/\Delta)^\times .
\]
In particular \(D\) is even. Choose a unit class
\(\gamma\bmod\Delta\mathcal O_K\) equal to \(5\) modulo
\(2^{a+1}\), a rational primitive root modulo \(l\), and
one modulo \(3q\). At \(\beta\) give it nonsquare norm.
This is possible by surjectivity of each finite field norm
in the unramified product. For a generator in this class
of positive field norm a rational prime \(p\), we have
\[
 v_2(p-1)=2+v_2(d),\qquad p\not\equiv0,1\bmod l,
 \qquad \left(\frac{-\beta}{p}\right)=-1 .
\]
The first assertion follows from \(p\equiv5^d\bmod 2^{a+1}\)
by successive squaring. The last follows by reciprocity since
\(p\equiv1\bmod4\). Thus the pairing theorem applies to
all the prime ideals we shall use. Require their norms to
exceed \(10+\Delta+d\), and exclude ramification.

\paragraph{The polynomial.}
Fix \(m=k-1\) and take nonzero integer weights \(c_j\) of
absolute value at most two and sum one. For odd \(m\)
use \(1\) followed by pairs \(1,-1\), and for even \(m\)
use \(2,-1\) followed by such pairs.
Choose an even \(M>2m+2\).
The positive labels \(L_j=L(k,j)\) are injective, computable
with a decidable range and computable inverse. Start them
above the orders at one fixed prime over \(q\) of all nonzero
\(u-1\) with \(u,u+\Delta\in\mathcal O_K^\times\).
This finite list is effective by the two-term unit equation
bound~\cite[Theorem 1]{GY36}, after allowing the primes of
\(\Delta\).
For \(t\in B\) put
\begin{align*}
 C(t)&=(1+\Delta)^2 q^M(1+2qt)^D,\\
 H(t)&=\prod_{j=1}^{d+1}(1+\beta j^2 C(t)^2),\\
 x_j&=1+\Delta H(t) q^{L_j}(1+qZ_j),\qquad
 w=\sum_{j=1}^m c_jx_j .
\end{align*}
Set
\begin{equation}\label{eq:primegraph88}
    P_k(t,\mathbf Z,V)=
       V\big(1+C(t)(w-1)\big)
                     \prod_{j=1}^m x_j(x_j+\Delta)-1 .
\end{equation}
No factor of \(H(t)\) vanishes, since \(-\beta\) has odd
valuation at every prime over \(\beta\), and \(C(t)\ne0\)
by integrality at \(q\).
For every solution, all factors multiplied by \(V\) are
units. At every prime over \(q\),
\(\operatorname{ord}(x_j-1)=1+L_j\), since \(q\) is
unramified and \(H(t)\equiv1\bmod q\). Thus an entry
determines its position and \(k\). The map \(t\mapsto C(t)\)
is injective on \(B\). Equal values give a root of unity
as the ratio of the two factors \(1+2qt\). It is one
modulo \(q\mathcal O_K\), hence one by the norm bound
\(2^d<q^d\) for the difference from one.

\paragraph{Bounding all possible arguments.}
Write \(\mathcal H(y)=\exp h(y)\). For each \(\mathfrak p\)
in the support, \(1+\beta j^2 C^2\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p} C)\).
This uses the nonsquare condition and the cutoff on \(p\).
At each archimedean embedding, for all but at most one
\(j\in\{1,\ldots,d+1\}\),
\[
 |1+\beta j^2(\sigma C)^2|\ge c_0\max(1,|\sigma C|)^2
\]
with an effective \(c_0>0\). Indeed on the unit disc subtract
two such expressions after division by the respective \(j^2\),
and outside it use \(\beta|\sigma C|^2-1\).
Choose a single \(j\) good at every embedding.
For \(y\in B\setminus\{0\}\) put
\(N^+(y)=\prod_{\mathfrak p}
 (N\mathfrak p)^{\max(0,\operatorname{ord}_{\mathfrak p}y)}\).
By the product formula, the norm of the positive divisor
of this good factor, all of it outside \(S\), is at least
\(c_0^d\mathcal H(C)^{2d}\).
For a solution the factor divides every \(x_i-1\) outside
\(S\). The elementary height inequalities for a power and
an invertible affine map therefore give
\begin{equation}\label{eq:heightunits88}
      \mathcal H(t)^{2dD}\ll N^+(x_i-1).
\end{equation}
The constant depends effectively on \(K,k\) and the fixed
choices. The bound holds even if more permitted primes
are subsequently inverted.

For finite support \(T\), list all \(u\) with
\(u,u+\Delta\in B_T^\times\) by the same unit equation
bound as before. The value \(u=1\) is impossible by the
cutoff on \(1+\Delta\). The labels give a finite list
of possible tuples across \emph{all} \(k\), and
\eqref{eq:heightunits88} gives a finite computable list of
arguments for each. Indeed the number of elements of \(K\)
of height \(\mathcal H\le Y\), \(Y\ge1\), is \(O_d(Y^{d(d+1)})\).
Their primitive minimal polynomials have degree at most \(d\)
and coefficient sizes at most \(2^d Y^d\) by the product
formula for the height in terms of conjugates and the leading
coefficient. Round the bounds outwards and list all roots in
\(K\). The entries and argument determine the witnesses by
division. Their finite divisors decide ring membership.
Thus for tuples using only old entries there is a finite
list of primes outside which adjoining new primes cannot
supply any new solution.

\subsection{Adding one solution}

Fix a finite support \(T\) already constructed and \(t\in B_T\).
The chosen generators of the primes have class \(\gamma\)
and are positive at all real embeddings.
Write \(C(t)=a_0/d_0\) in coprime integral elements by taking
\(d_0\) to be the product of those generators raised to the
denominator orders. The orders are multiples of \(D\),
since the fixed factors of \(C\) and \(2q\) are prime to \(T\).
Thus \(d_0\equiv1\bmod\Delta\), and \(d_0,a_0\)
are positive at real embeddings.
In \(m+1\) variables over \(\mathcal O_K\) seek prime
elements on the forms
\begin{equation}\label{eq:formsunits88}
 Q,\quad A_i,\quad A_i+\Delta Q\quad(1\le i\le m),\quad
   d_0Q+a_0\left(\sum_i c_i A_i-Q\right).
\end{equation}
Require \(Q\equiv\gamma\bmod\Delta\) and, outside \(T\),
\[
 A_i\equiv(1+\Delta H(t) q^{L_i})Q
           \pmod{\Delta H(t)q^{L_i+1}} .
\]
Require \(Q\) to be a unit at all the prescribed primes.
Every form has class \(\gamma\) modulo \(\Delta\).

At prescribed primes outside \(\Delta\), \(A_i\equiv Q\)
and \(1+\Delta\) is a unit, since \(H(t)\equiv1\) at any
prime dividing \(1+\Delta\). Thus all forms are local units.
At unprescribed primes away from \(d_0(1+\Delta)\) take
\(Q=A_i=1\). At primes dividing \(1+\Delta\), the last
form reduces to \(d_0Q\) and the \(A_i\) can avoid \(0,1\)
with \(Q=1\), as these primes are odd. At a prime dividing
\(d_0\) take \(Q=1\) and all \(A_i=1+v\), choosing \(v\)
outside \(0,-1,-1-\Delta\). The last form reduces to
\(a_0v\). This proves local admissibility.

The forms are pairwise nonproportional. When \(m=1\)
the last root in \(A_1/Q\) is \(1-1/C(t)\), of order
\(-M\) above \(q\). For \(m>1\) all the \(A_i\) occur in
that form. Choose a fixed small convex box in the space
of integral basis coordinates about \(Q=1,A_i=2\), so all
forms at every embedding have modulus bounded away from
zero and at real places are positive. Dilate by \(X\).
Impose the required congruences by one lattice coset in
each variable, fixing a permissible unit value of \(Q\)
locally. Kai's Theorem 12.1 and Remark 12.3~\cite{Kai88}
give, with \(u=d(m+1)\),
\begin{equation}\label{eq:countprimes88}
             \gg X^u/(\log X)^{2m+2}
\end{equation}
tuples with distinct rational prime norms.
Indeed the coset substitution is invertible over \(\Q\)
in lattice coordinates. On the kernel of one linear part
another has full rational rank \(d\) by independence over
\(K\). The local factors are positive by the checks above
and the Chinese remainder theorem. The norm of each value
is comparable with \(X^d\). Among prime ideal powers, values
whose norm is a proper prime power cost \(O(X^{d/2}\log X)\)
possibilities for a single form. There are at most \(d\)
prime ideals over a rational prime, and only boundedly many
associates per ideal in the box since their quotients are
units bounded in all embeddings. Each value fixes one
variable given the others. Equal norms cost \(O(X^{u-1})\)
by the polynomial grid bound, since on the kernel of one
form the other can be nonzero. These losses remain negligible
with logarithmic weights.

\paragraph{Identities forced by the new units.}
In the ratios \(z_i=A_i/Q\) write
\[
                Y=1+C(t)\left(\sum_i c_i z_i-1\right).
\]
Suppose two rational functions \(U,U+\Delta\) are both
products of integer powers of \(z_i,z_i+\Delta,Y\) times
\(T\)-units. Then either both are constant or
\begin{equation}\label{eq:rigidunits88}
                   U=z_i\quad\text{or}\quad U=-\Delta-z_i.
\end{equation}
Here is a direct proof. Write \(U=P/R,\ U+\Delta=P'/R\)
using a common product of the pole factors, with
the factors normalised as displayed. The three products
are pairwise coprime, and \(P'-P=\Delta R\).
In the nonconstant case their maximum degree \(e\)
is at most \(2m+1\). Restrict to a general affine line,
which preserves degrees and avoids simultaneous zeros.
The three fibres over \(0,-\Delta,\infty\) together have at
most \(2m+2\) points including infinity, and at least
\(e+2\) by Riemann--Hurwitz.

Compare the top degree \(e\) terms at a prime over \(q\),
using the minimum order of the coefficients of each form.
The first two orders when present are \(M\) times the
respective exponents of \(Y\), by multiplicativity of the
Gauss valuation. The third is one modulo \(M\). The minimum
must occur twice, so both \(P,P'\) have degree \(e\)
and equal exponents of \(Y\), necessarily zero.
Modulo that prime they are equal monomials up to their
unit coefficients. Thus each active coordinate occurs
in both with equal exponent \(v>0\), using opposite shifts.
No such coordinate occurs in \(R\).

Specialise one active coordinate to the root of its factor
in \(P\). When \(m>1\), every factor of \(R\) remains
nonconstant and coprime to every remaining factor of \(P'\).
For \(Y\) this follows from the number of remaining variables,
or from the negative order of its remaining root above \(q\)
if just one remains. Hence \(R=1\) and there is no other
active coordinate. When \(m=1\), \(R\) is a power of \(Y\),
which is a unit above \(q\) at the chosen endpoint.
In both cases the order comparison there gives \(v=1\).
In the latter case, \(Y\) vanishes modulo every prime above
two at the endpoint, as \(C(t)\equiv1\bmod2\) and both
endpoints are even. Dividing the specialised identity by
\(\Delta\) shows \(R\) is a unit there, so again \(R=1\).
The two affine possibilities are exactly \eqref{eq:rigidunits88}.

\paragraph{Excluding unintended solutions.}
Adjoin the prime ideals of the forms, obtaining \(T'\).
Every \(T'\)-unit is a \(T\)-unit times a product of integer
powers of the new elements, since their ideals are distinct
primes. By Lemma~\ref{lem:twounits88} the possible entries
\(U,U+\Delta\in B_{T'}^\times\) have logarithmic height
\(X^{o(1)}\). Their exponents at the new primes have
absolute value \(X^{o(1)}\). Removing the corresponding
powers of elements of height \(O(\log X)\) leaves \(T\)-units
of height \(X^{o(1)}\). There are \(X^{o(1)}\) such units
since the old generators are fixed and the logarithmic
embedding modulo torsion is a lattice.

For each choice substitute the forms for the new elements
in the relation between the two units. If this is not an
identity, clearing denominators excludes \(O(X^{u-1+o(1)})\)
tuples in total by the grid bound. Indeed the degrees and
number of polynomials are \(X^{o(1)}\), and passing from
\(K\)-variables to integral basis coordinates preserves
nonzero polynomials by dominance. In an identity the two
homogeneity degrees are zero by simultaneous rescaling.
Divide by the appropriate powers of \(Q\) and absorb
\(d_0\) into the \(T\)-units. A constant uses no new factors
by unique factorisation. Otherwise \eqref{eq:rigidunits88}
applies, and \(-\Delta-z_i\) reduces to \(-1\) above \(q\),
so it cannot be used as an entry. Thus the only possible
new entries are the \(z_i\). They are new because of the
prime denominator \(Q\), and have the intended labels.

By \eqref{eq:heightunits88} and the finite list argument,
choosing the new norms large enough excludes changes using
only old entries. Any new solution must therefore use the
current \(k\), with \(z_i\) in a nonempty set \(I\) of
positions and fixed old entries \(\xi_i\) in the others.
For a possible new argument \(t'\) we have
\[
 \mathcal H(t')^{2dD}\ll N^+(z_i-1)
       \le |N_{K/\Q}(A_i-Q)|\ll X^d \qquad(i\in I).
\]
There are \(O(X^\delta)\) possibilities, with
\(\delta=d(d+1)/(2D)<1\). This bound lists elements of
the fixed field before specifying the new primes. Keep
only those integral above \(2q\).
The remaining test is that
\[
  1+C(t')\left(\sum_{i\in I} c_i A_i/Q+
                          \sum_{i\notin I} c_i\xi_i-1\right)
\]
be a \(T'\)-unit. Its logarithmic height is \(O(\log X)\).
As above this leaves only \((1+\log X)^{O(1)}\) unit
expressions per candidate. Nonidentities cost
\(O(X^{u-1+\delta}(1+\log X)^{O(1)})\) points in total.

In an identity the numerator after multiplication by \(Q\)
is proportional to one of the prime forms. It involves an
active coordinate, and in the singleton case its root in
that coordinate has order \(-M\) above \(q\), since all old
entries are integral there. Thus it must match the last form
of \eqref{eq:formsunits88}. This forces all coordinates active.
Setting all \(A_i=Q\) fixes the scalar, and comparison gives
\(C(t')=C(t)\), hence \(t'=t\). Conversely the required
solution exists. The congruences give \(Z_i\) outside \(T'\)
integrally, and the product defining \(V^{-1}\) is a unit.
A prescribed finite list of nonzero polynomials in the
ratios can also be avoided at cost \(O(X^{u-1})\). All
losses are smaller than \eqref{eq:countprimes88} for large \(X\).

\begin{proof}[Proof of Theorem~\ref{th:units88}]
Use the pairing polynomial of Theorem~\ref{th:cyclopair87}
in a fixed binary tree and pair the result with an ordinary
integer code for \((i,r)\). This gives \(J_{i,r}\) with
disjoint injective images on the eventual ring. At every
stage enumerate requests over the current finite localisation
by dovetailing the programs on its tuples, including all
\(k\ge2\). For each distinct output request one solution at
\(t=J_{i,r}(\mathbf t)\) for that \(k\). Suppress duplicates,
and serve the first waiting request if any. This schedule
uses no oracle for the final support. Each tuple uses finitely
many denominators. Use the first stage-many programs,
tuples in a fixed enumeration of \(K\), values of \(k\)
and computation steps, testing membership in the current ring.

There are no solutions at the start by the label choice.
For each request search for a block as above by enumerating
integral tuples, checking the congruences, prime ideals,
signs and avoidance, and comparing the complete finite
solution lists before and after adjoining the block.
The exclusions prove termination, without an effective error
term for the prime asymptotic. Require the new norms to
exceed all old ones, the stage number, \(2^{j^2}\) and a
cutoff at which \(b\) reaches \(j\), where \(j\) is the
total size after the block. This proves recursiveness and
both sparsity bounds. The support is infinite since some
program prints infinitely many distinct numbers. Every
eventual solution occurs at a finite stage. This proves
\eqref{eq:count88}.

At fixed input the \(x_i\) are invertible affine coordinates.
The equation is a graph over the complement of the \(2m+1\)
hyperplanes, so is smooth, geometrically integral and rational
of degree \(2m+2\). Each \(x_i\) is a unit, hence constant on
any affine line mapping into the graph. At stage \(n\)
avoid in the new ratios the first \(n\) nonzero polynomials
in \(m\) variables over \(K\) in a fixed enumeration.
Since the ratios on the new solution are precisely its
\(x_i\), any proper closed subset of a fixed fibre contains
only finitely many of its ring points. For coefficients
over an algebraic closure take a product of conjugates.

Finally suppose \(\mathfrak p\in S\) lies over
\(\mathfrak l\) in a proper subfield \(L\).
Its relative ramification index and residue degree are one.
Since \([K:L]>1\), another prime of \(K\) lies over
\(\mathfrak l\). That prime is not inverted, so an element
of \(B\cap L\) has nonnegative order at \(\mathfrak l\).
All other primes of \(L\) give the same integrality
immediately.
\end{proof}

\begin{corollary}\label{cor:units88}
On \(B\) all computably enumerable predicates have
single-fold definitions by quartics in two witnesses.
This witness count is optimal in general. A finite system
of polynomial equations over \(B\) can be replaced by a
single integer polynomial with two witnesses preserving
its solution count at every input. The same representations
exist with three witnesses of total witness degree six and
four of total witness degree eight.
\end{corollary}
\begin{proof}
Print zero once on acceptance. For a system enumerate
solutions in the recursive ring, printing a distinct natural
number for each tuple. For the lower bound, factor a
univariate polynomial over \(K\) and test its roots in
\(B\), handling the zero polynomial separately. Thus one
witness cannot represent the halting set on ordinary
integer inputs.
\end{proof}

For \(K\ne\Q\) this gives equations with integer coefficients
and integer inputs on a ring having no extra rational numbers.
It does not give witnesses in \(\Z\). Indeed for ordinary
integer inputs any solution of \eqref{eq:primegraph88} over
\(\mathcal O_K\) would give an entry with both translates
ordinary units, contrary to the starting labels. More
generally for inputs in a proper subfield the witnesses
together with the inputs must generate \(K\), by the
intersection assertion and the same argument.

\begin{example}\label{ex:prime88}
To see the four prime forms directly, use small illustrative
constants \(\Delta=10,\ q=5,\ C=25,\ H=1,\ L_1=1\) and \(m=1\)
in the algebraic identities. These are not the full parameter
choices of the theorem. In the Gaussian integers put
\[
 Q=3+2\mathrm i,\quad R=2-\mathrm i,\quad
 A=Q+50(Q+5R)=653-148\mathrm i .
\]
The norms of \(Q,A,A+10Q,Q+25(A-Q)\) are respectively
\(13,448313,482873,278207513\), all prime.
On inverting these four elements take
\[
 Z=R/Q,\qquad x=A/Q,\qquad
 V=\frac{Q^3}{A(A+10Q)(Q+25(A-Q))}.
\]
Then \(x=1+50(1+5Z)\) and \(Vx(x+10)(1+25(x-1))=1\).
The reductions of \(\mathrm i\) at the four primes are
\(5,396822,471561,7942428\), respectively. At the other
prime above each norm the corresponding element is a unit.
The script \path{verification88/units88.py} checks these
claims and the nonsquare calculation for \(9861\) triples
\((p,j,c)\) with \(7\le p<350,\ p\equiv1\bmod4\),
\((\frac{-5}{p})=-1,\ 1\le j\le3\) and \(c\bmod p\).
\end{example}

\section[Counting on plane cubics]{Prescribing solution counts on a plane cubic}
\label{sec:cubic88}

We can remove the third linear factor from the quartic in
two witnesses. We vary the distance between the two remaining
zeros and impose a congruence at a high power of that distance.
The quotient of the two units detects an unwanted point even
when their common scale has changed.

\begin{theorem}\label{th:cubic88}
For every number field \(K\) the conclusions of
Theorem~\ref{th:units88} for \(k=2\) hold with witness
degree three on a separately constructed support.
In particular the ring \(B\) is recursive, satisfies
\(B\cap L=\mathcal O_L\) for every proper subfield \(L\)
and admits single-fold definitions of all computably
enumerable predicates by one integer equation in two
witnesses, linear in the second. Every fibre at a ring
input is isomorphic over \(K\) to the projective line
with three rational points removed.
\end{theorem}

\subsection{The distance and the ratio}

Retain the residue conditions of Section~\ref{sec:units88}.
Write \(d=[K:\Q]\). With the prime \(\beta\) chosen there
let
\[
 G(X)=\prod_{j=1}^{d+1}(1+\beta j^2 X^2),\qquad
 g(t)=G(1+qt),\qquad f(t)=\Delta g(t)^{3D}.
\]
Choose the unramified prime \(q\) after \(\beta\) and
outside the prime divisors of \(6l\beta G(1)G'(1)\).
We may increase the power of two in \(\Delta\), extending
the class of the prime generators by the same scalar \(5\)
at two. This preserves the conditions for pairing. Use the
larger cutoff on the inverted primes as well.
Here \(D\) is chosen after the final choice of \(\Delta\)
and is a multiple of the exponent of
\((\mathcal O_K/\Delta\mathcal O_K)^\times\).
At primes above \(q\), \((G(X)-G(Y))/(X-Y)\) takes unit
values when \(X,Y\equiv1\bmod q\), by its value at \((1,1)\).
Thus \(g\) is injective on \(B_S\). If \(f(t')=f(t)\),
then \(g(t')/g(t)\) is a root of unity congruent to one
modulo \(q\) at every place over \(q\), hence one by the
norm bound. Thus \(f\) is injective too. For any \(t,t'\)
in this ring \(f(t')/f(t)\equiv1\bmod q\) locally there.

Define
\[
         M(t)=d^{-1}\log N^+(f(t)).
\]
For every permitted support \(S\), finite or infinite,
\(f(t)\ne0\), and no prime of \(S\) has positive order on it.
Indeed at such a prime each factor of \(g\) has order
\(2\min(0,\operatorname{ord}_{\mathfrak p}(1+qt))\).
The good-factor estimate preceding \eqref{eq:heightunits88}
applies with \(C=1+qt\). Every factor has nonnegative
order outside \(S\). We obtain
\[
 M(t)\ge\log\Delta+3D(\log c_0+2h(1+qt)),
 \qquad h(f(t))\le C_1 M(t)
\]
where the first estimate can also be used with the
parenthesis replaced by its positive part, since
\(N^+(g(t))\ge1\). In particular \(M(t)\ge1+6h(t)\)
by choosing \(\log\Delta\ge1+6\log(2q)-3\log c_0\)
with \(c_0\le1\), using \(h(1+qt)\ge h(t)-\log(2q)\)
and \(D\ge1\). This gives the second estimate with
effective \(C_1\).

For an integer \(b_0>2C_1+14\) put
\begin{equation}\label{eq:cubic88}
 x=1+f(t)^{b_0}(1+qZ),\qquad
 y=x+f(t),\qquad P(t,Z,V)=Vxy-1.
\end{equation}
At any solution \(x,y\) are units and \(x\ne1\).
Writing \(z=y/x\), the height of \(x-1\) is at least
\(b_0 M(t)\) by divisibility outside \(S\). As
\(x=f(t)/(z-1)\), we have
\begin{equation}\label{eq:large88}
 h(z)\ge (b_0-C_1) M(t)-2\log2> 10 M(t).
\end{equation}
On the other hand the positive divisor of \(z-1\) outside
\(S\) is exactly that of \(f(t)\). With absolute values
normalised as before this gives
\begin{equation}\label{eq:mass88}
 h(1-z)=M(t)+
       \sum_{v\in S\cup V_\infty}\log^+ |1-z|_v^{-1}.
\end{equation}

For a fixed finite \(T\) and \(z\in B_T^\times\setminus\{1\}\),
the sum in \eqref{eq:mass88} over \(T\cup V_\infty\) is
at most \(C_T\log(2+h(z))\) with effective \(C_T\).
This is the logarithmic forms bound of Evertse and Gy\H ory
as stated in \cite[Proposition 5]{Gyory88}, with \(\alpha=1\)
and fixed generators of the unit group modulo torsion.
A finite unit group is immediate. Consequently the entire
list of \((t,Z,V)\) over \(B_T\) is finite and computable.
Indeed \eqref{eq:large88}--\eqref{eq:mass88} bound \(h(z)\)
effectively since \(h(1-z)\ge h(z)-\log2\). Then \(h(t)\)
is bounded, and the two elements determine both witnesses.
The bound for \(h(z)\) is independent of \(b_0>C_1+14\).
For the empty support increase \(b_0\) so that
\eqref{eq:large88}, using \(M(t)\ge1\), excludes that
entire bounded range.

\begin{lemma}\label{lem:ratio88}
When the size of the finite support stays bounded and
its prime norms are at most \(X^{O(1)}\), all solutions
have \(h(z),h(t),h(x),h(y)\le X^{o(1)}\).
\end{lemma}
\begin{proof}
Suppose \(H=h(z)\ge X^\epsilon\) along a sequence.
The archimedean contribution in \eqref{eq:mass88} is
\(o(H)\), by the same logarithmic forms argument as
in Lemma~\ref{lem:twounits88}. The bases have heights
\(O(\log X)\) because \(z\) is a unit on a bounded number
of primes. The finite mass in \eqref{eq:mass88} on the
support alone is therefore between \(H/2\) and \(2H\).
Use the determinant argument of Lemma~\ref{lem:heights88}
with \(z_0=z\), using only this part of the positive divisor
of \(1-z\) to form \(\mathfrak q_0\). More explicitly,
if the sum of the \(L(\mathfrak p)\) on the support is
at most \(C\log X\), use \(D_0=\lfloor H/(6C\log X)\rfloor\).
Rounding loses at most \(C\log X\) in \(L(\mathfrak q_0)\),
which remains comparable to \(\log X\).
The bases for \(z_0^{h_K\mu}\) are units there, and the
remaining determinant proof only uses the resulting
congruence, the bounded number of primes in this ideal
and the generator bounds for \(z_0\). No control on
the number of primes of \(1-z_0\) off the support is
needed. The same contradiction bounds \(h(z)\).
Now use \eqref{eq:large88} and \(x=f(t)/(z-1)\).
\end{proof}

\subsection{A sieve for the quotient}

Fix an old finite support \(T\) and a desired input \(t\in B_T\).
Write \(f(t)=a_0/d_0\) in coprime integral elements by using
the old generators for the denominator, as in
\eqref{eq:formsunits88}. Thus \(d_0\equiv1\bmod\Delta\)
by the exponent \(3D\), \(a_0\equiv0\bmod\Delta\), and both
elements are positive at every real embedding. Seek prime
values of
\begin{equation}\label{eq:triple88}
                   Q,\quad A,\quad d_0 A+a_0 Q
\end{equation}
with \(Q\equiv\gamma\bmod\Delta\), and away from \(T\)
impose
\[
     A\equiv(1+f(t)^{b_0})Q\bmod q f(t)^{b_0},
\]
taking \(Q\) a local unit at these prescribed primes.
All forms have class \(\gamma\). At a prescribed prime
\(A\equiv Q\), \(a_0\equiv0\) and \(d_0\) is a unit.
At a prime dividing \(d_0\) take \(A=Q=1\). Elsewhere
take \(Q=1\) and avoid the two forbidden values of \(A\),
possible since all dyadic primes were prescribed.
The preceding prime count therefore gives
\(\gg X^{2d}/(\log X)^3\) tuples with distinct prime norms
of size comparable to \(X^d\).
Let \(T'\) adjoin their prime ideals. The intended solution
has
\[
              x_0=A/Q,\qquad z_0=1+f(t)Q/A .
\]
The congruences supply \(Z\) and \(x_0,x_0+f(t)\) are units.

Consider a solution at some \(t'\in B_{T'}\) and denote
its first unit by \(x'\) and its quotient by \(z'\).
Lemma~\ref{lem:ratio88} and the fixed unit lattice, exactly
as in Section~\ref{sec:units88}, leave \(X^{o(1)}\)
possibilities for multiplicative expressions \(\mathcal X,\mathcal Z\)
specialising to \(x',z'\). They are products of integer powers
of the three forms times old units. Their absolute exponents
and the logarithmic heights of their scalar factors are
\(X^{o(1)}\). A necessary condition is
\begin{equation}\label{eq:power88}
             \mathcal X(\mathcal Z-1)/\Delta
                         \ \text{specialises to a cube in }K .
\end{equation}
The following argument gives uniformity as the powers vary.

\begin{lemma}\label{lem:sievecubic88}
Except on \(O(X^{2d-1/5+o(1)})\) tuples in total,
\eqref{eq:power88} with \(\mathcal Z\) nonconstant requires
that \(\mathcal Z\) be a fractional linear function of
\(s=A/Q\) taking \(0,-f(t),\infty\) bijectively onto
\(0,1,\infty\).
\end{lemma}
\begin{proof}
Write \(\mathcal Z=cQ^n s^a(s+f(t))^b\), with \(c\ne0\).
Use rational primes \(p\) between \(X^{1/5}\) and \(2X^{1/5}\)
splitting completely in the normal closure of \(K(\sqrt{-3})\).
By Chebotarev there are \(\gg X^{1/5}/\log X\).
At each take one place of residue field \(\F_p\). Discard
fixed bad primes and primes where a nonzero scalar in
the two expressions fails to be a unit. These cost
\(X^{o(1)}\) primes by their heights. All nonzero exponents
and their nonzero sums occurring below have absolute value
less than \(p\) for large \(X\).

If \(n\ne0\), fix any \(s\ne0,-f(t)\) modulo \(p\).
As a function of \(Q\), \(\mathcal Z-1\) has simple
zeros away from zero and infinity over the algebraic closure.
The factor \(\mathcal X\) has neither zeros nor poles there.
If \(n=0\), vary \(s\) for each \(Q\ne0\). As a function
of \(s\), \(\mathcal Z\) has zeros and poles only in
\(\{0,-f(t),\infty\}\). If the entire inverse image of one
is also in this set, its degree is one by Riemann--Hurwitz
applied to the three fibres. The degree is determined by
\(a,b,-a-b\) and is unchanged on reduction. When it is
one the remaining endpoint must map to one. Unless that
identity holds in \(K\), discard the primes where it holds
on reduction, again at cost \(X^{o(1)}\) by the height
of the difference from one. Thus outside the stated
alternative there is a zero of \(\mathcal Z-1\) off
the three endpoints. Its multiplicity is one or two
since the logarithmic derivative is
\[
                     \frac a s+\frac b{s+f(t)}
\]
with nonzero numerator of degree at most one over the
common denominator. Here too \(\mathcal X\) is a unit
at that zero.

In either case the function in \eqref{eq:power88} has
a zero of multiplicity prime to three. The smooth
projective model of its cube root is geometrically
integral of genus \(X^{o(1)}\), by tame Riemann--Hurwitz
since the degree of the function is \(X^{o(1)}\).
By Hasse--Weil it has at most \(p+1+X^{o(1)}\sqrt p\)
points. Since \(p\equiv1\bmod3\), each nonzero cube
value contributes three points. Indeed off the zeros and
poles the cover is finite \'etale and hence already normal.
Including zeros, poles
and exceptional endpoints among the allowed residues
still leaves at most half of all residue pairs for large
\(X\). A global cube reduces to a cube whenever the
expression is defined with nonzero reduction.

In the \(2d\) integral basis coordinates reduction to each
residue pair is surjective with equal fibres. For a box of
side comparable with \(X\) containing the original region,
let \(I_p\) indicate a forbidden residue and \(\mu_p\ge1/2\)
its proportion modulo \(p\). Average over integer points
in the box. For \(p\ne p'\), the Chinese remainder theorem
and counting residue classes in intervals give
\[
  \mathbb E (I_p-\mu_p)(I_{p'}-\mu_{p'})
                           =O_d(pp'/X).
\]
With \(J\) usable primes the second moment of the sum
of the centred indicators is \(O(J+J^2 X^{-3/5})\).
On a surviving tuple the absolute sum is at least \(J/2\).
This proves the bound, including the union over all
\(X^{o(1)}\) expressions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cubic88}]
First let \(\mathcal Z\) be constant. Unique factorisation
forces all three new exponents to vanish, so \(z'\) is
an old unit. For each such choice, discard tuples for which
a new prime divides \(z'-1\). Only \(X^{o(1)}\) rational
primes can occur, by the height bound. Equality of a form
norm to a fixed prime costs \(O(X^{2d-1})\) by the grid
bound. Over all choices this loss is negligible.
Now the sum in \eqref{eq:mass88} for the enlarged support
equals the corresponding sum for the old one. The fixed
bound for \(T\) therefore applies, even if the proposed
argument has new denominators. Both \(z'\) and \(t'\)
belong to a fixed finite list, hence so do the witnesses.
For sufficiently large new primes all such solutions are old.

In the nonconstant case apply Lemma~\ref{lem:sievecubic88}.
The six fractional linear functions are the six permutations
of \(0,1,\infty\) acting on \(z_0\).
At a place over \(q\) we have \(x_0,x'\equiv1\) and
\(z_0,z'\equiv1\). Only \(z_0\) and \(1/z_0\) remain.
The reciprocal gives
\[
             f(t')/f(t)=-x'/(x_0 z_0)\equiv-1\bmod q,
\]
a contradiction. Hence \(z'=z_0\) and
\(\lambda=x'/x_0=f(t')/f(t)\) is a \(T'\)-unit.
Both distances have no positive orders on \(T'\), so
their positive divisors coincide. In particular
\(M(t')=M(t)\). Outside \(T'\) both \(x'-1\) and \(x_0-1\)
are divisible by that common divisor to power \(b_0\).
If \(\lambda\ne1\), since \(x_0\) is a unit,
\[
 b_0 M(t)\le h(\lambda-1)
       \le h(f(t'))+h(f(t))+\log2
       \le 2C_1 M(t)+\log2 .
\]
We take \(b_0>2C_1+14\) as well as the initial requirement.
This contradiction proves \(\lambda=1\), giving \(t'=t\)
by injectivity and then \(x'=x_0\). The solution is unique
among the new ones, and is new because \(A/Q\) has a pole
at the prime of \(Q\).

The search can check complete lists over each finite
support by \eqref{eq:mass88}. Apply the schedule of
Theorem~\ref{th:units88} with \(k=2\) alone. The same
pairing, prime restrictions, sparsity, proper-subfield
intersection and count argument apply. At a fixed argument,
\(x/f(t)\) identifies the fibre with the affine line
minus \(0,-1\), as \(f(t)\ne0\). This proves the geometric
assertions as well.
\end{proof}

\begin{example}\label{ex:sieve88}
For a small instance of the exceptional permutation, take
\(s=3\), \(f=5\) and a place over five. Then
\(z_0=8/3\equiv1\bmod5\), and
\((1/z_0-1)/(z_0-1)=-3/8\equiv-1\bmod5\).
For the multiplicity check take the rational function
\(-4s(s+5)/25\). Its difference from one is
\(-(2s+5)^2/25\). The double zero at \(-5/2\) suffices
for the cubic cover to be geometrically integral, although
it would give no such argument for a square root.
For \(p=103\), the same rational function minus one
takes cube values or meets one of the two finite omitted
endpoints at just \(35\) of the \(103\) residues.
The exact counts for eight primes appear in
\path{verification88/cubic88.py}.
\end{example}

This method needs neither an effective linear \(abc\)
inequality nor a rank hypothesis. One infinite support works
simultaneously for every program and arity. For inputs
from a proper subfield, a solution contained in that
subfield would already occur on the empty support, which
the choice of \(b_0\) excludes. Thus even this reduction of
the degree does not descend to ordinary integer witnesses.

\subsection{Why degree three is necessary for finite counts}

We give a short argument for prime ideals individually,
including sets that are not stable under conjugation.
For higher ranks one can use binary planes through a given
point instead of an approximation theorem for integral points.

\begin{theorem}\label{th:optimal88}
Let \(K\) be a number field. Given a polynomial over \(K\)
of degree at most two in any positive number of variables,
one can compute a finite list of \(K\)-points containing
every solution over \(B_S\) whenever that solution set is
finite. The list is independent of the set of prime ideals
\(S\). If \(S\) is recursive, the exact finite set is thus
computable under the finiteness promise.
\end{theorem}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). There is a
nonzero integer \(m\) with \(mD^{-1}\) integral. A change
of \(y\) by a vector in \(m B_S^n\) therefore preserves
the allowed coset. A linear equation has either an easily
listed unique root in one variable, no point, or infinitely
many points by translation. For \(r>0\), if some
\(\lambda_j\ne0\), vary \(y_1\) by multiples of
\(m\lambda_j\) and compensate with \(y_j\). If all
\(\lambda_j=0\) and \(r<n\), vary a free coordinate.
Thus only full rank remains. In rank one list both possible
roots. If \(c=0\) list just the origin in the new coordinates,
since scaling a nonzero solution by integers one modulo \(m\)
would give infinitely many.

Suppose \(n=r\ge2,\ c\ne0\) and a point \(y\) exists.
If \(q\) is isotropic at some archimedean or inverted
place \(v\), there is a vector in \(y^\perp(K_v)\)
of norm \(-c\). Indeed choose a local isotropic vector
not orthogonal to \(y\) and scale it so its projection
onto \(K_v y\) is \(y\), then subtract \(y\).
Such a choice is possible because isotropic vectors span a
nondegenerate isotropic space. To see this split a hyperbolic
plane, and add a vector from that plane of the required norm
to each vector in its orthogonal complement.
By density choose \(w\in y^\perp(K)\) with \(q(w)\ne0\)
and \(-q(w)/c\) a square at \(v\). The binary plane
through \(y,w\) has form \(c\) times the norm on
\[
                 E=K[T]/(T^2+q(w)/c)
\]
and this algebra splits at \(v\).

When \(E\) is a field, its ring of integers localised
above \(S\) has a norm-one unit \(\epsilon\) of infinite
order. At a split archimedean place the ordinary unit
rank increases by Dirichlet's theorem. At a split inverted
place take \(\pi/\bar\pi\), with \(\pi\) generating a
principal positive power of one of the primes over that place.
If \(E=K\times K\), use \((u,u^{-1})\) for a unit of
infinite order in \(B_S\), available if \(S\ne\varnothing\)
by the same principal-power argument, or if the unit rank
of \(K\) is positive. The orbit of \(1\in E\), corresponding
to \(y\), then supplies infinitely many allowed points.
Indeed clear the denominators of the linear identification
from a \(\Z\)-basis of \(\mathcal O_E\) by an integer
\(m'\ne0\). A positive power of \(\epsilon\) is one modulo
\(mm'\) in the localisation, since this quotient is finite.
All its powers give the required congruence.

If \(S=\varnothing\) and the unit rank of \(K\) is zero,
the split case just omitted can be handled as follows.
For \(n=2\) and split form, write it as a product of two
integral linear forms up to a nonzero scalar.
Their values are integral factors of a fixed nonzero
element, a finite effective list since the unit group is
finite. For \(n\ge3\) we can ensure \(E\) is a field.
The nondegenerate form on \(y^\perp\) has dimension at
least two. At an auxiliary odd place of good reduction
where \(c\) is a unit it represents every nonzero residue
by a nondegenerate binary subform. Require \(-q(w)/c\)
to be a nonsquare unit there while retaining the original
local condition by weak approximation. This proves the
infinite-orbit assertion in this case as well.

It remains to bound solutions when the form is anisotropic
at every archimedean and inverted place. Then \(K\) is
totally real and the form is definite at every embedding,
so \(|\sigma y_i|\le\sqrt{|\sigma(c/a_i)|}\).
Put \(a=2\prod_i a_i\).
At an inverted place with a denominator of maximum order
\(e>0\), multiply the vector by a local uniformiser to
power \(e\) to get a primitive vector. Its value has order
at least \(2e\), and its partial derivative at a unit
coordinate has order at most \(\operatorname{ord}_v(a)\).
If \(e>\operatorname{ord}_v(a)\), Hensel's lemma gives
a nonzero local zero, a contradiction. Thus \(a y_i\)
are integral everywhere. The embedding bounds give a finite
box in the integral lattice. Enumerate it, include the finite
split binary list where applicable, undo the coordinate
change and test the equation. This list uses no information
on \(S\).
\end{proof}

\begin{corollary}\label{cor:sharp88}
On the ring in Theorem~\ref{th:cubic88} the minimum witness
count for all computably enumerable predicates with finite
fibres is two and the minimum witness degree is three, even
if arbitrarily many witnesses are allowed in the degree
comparison. Both minima are attained simultaneously with
one witness tuple at a true input.
\end{corollary}
\begin{proof}
A univariate equation is decidable by factorisation.
A quadratic representation with finite fibres would decide
membership by Theorem~\ref{th:optimal88}. Apply these
observations to the halting set on integer inputs and
use Theorem~\ref{th:cubic88} for the upper bounds.
\end{proof}

\section[Quadratics on the cubic ring]{Quadratic equations on the ring supporting the cubic}
\label{sec:units89}

The finite-fibre hypothesis of Corollary~\ref{cor:sharp88}
can be dropped by choosing the support more carefully.
We first describe the arithmetic questions that suffice for
quadratic equations on an arbitrary infinite recursive support.
We then arrange the answers while preserving every count in
Theorem~\ref{th:cubic88}.

\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Use the change \(y=Dx+t\) from Theorem~\ref{th:optimal88}.
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\subsection{Adding a prime without adding a point}

Let \(H/K\) be the narrow ray field for
\(\Delta\mathcal O_K\) and all real places, and let
\(\sigma\) be the Artin class of a totally positive lift
of \(\gamma\) from Section~\ref{sec:units88}. Use the
choices for \eqref{eq:cubic88}, with \(D\) also divisible
by \(2l\), and keep them fixed. A prime outside \(\Delta\)
has Frobenius \(\sigma\) in \(H\) precisely when it has a
totally positive generator congruent to \(\gamma\).
All supports in the next construction satisfy the original
norm and unramifiedness requirements.

\begin{lemma}\label{lem:oneprime89}
Let \(T\) be an old finite support. Given a finite Galois
extension containing \(H\) and a conjugacy class over
\(\sigma\), arbitrarily large degree-one primes of this
class can be adjoined to \(T\) without adding any solution
\((t,Z,V)\) of \eqref{eq:cubic88}. One can find such
primes effectively.
\end{lemma}
\begin{proof}
For large \(X\), Chebotarev gives
\(\gg X^d/\log X\) prime ideals of the class of norm in
\([X^d,2X^d]\) with rational prime norm. Those of higher
residue degree cost \(O_K(X^{d/2}\log X)\). Choose a
generator \(\pi\) as above for each. Multiplying it by
totally positive units congruent to one modulo \(\Delta\)
puts its logarithms, after subtracting the mean, in a
bounded fundamental domain by Dirichlet's theorem.
Thus all generators lie in one integral basis box of side
\(O(X)\).

By Lemma~\ref{lem:ratio88} any point after adjoining
\((\pi)\) has \(x=c_1\pi^a,\ z=c_2\pi^n\), with
\(c_1,c_2\) old units. The absolute exponents are bounded
by the heights times \(d/\log N(\pi)\), and the heights
of the two coefficients are \(X^{o(1)}\) as well.
There are \(X^{o(1)}\) expressions by the fixed unit lattice.
For \(n\ne0\) the function
\[
          (c_1/\Delta) U^a(c_2 U^n-1)
\]
has a simple zero away from zero and infinity. At \(U=\pi\)
it must be a cube. Use the primes of
Lemma~\ref{lem:sievecubic88} of size \(X^{1/5}\).
Outside \(X^{o(1)}\) exceptions the coefficients are units,
and the characteristic exceeds \(|n|\). A simple zero
remains over the algebraic closure. The cubic cover has
genus \(X^{o(1)}\) and at most half the residue values
are possible, including zeros and poles, by the same
Hasse--Weil count. Reduction of the \(d\) basis coordinates
onto a residue field of degree one is surjective.
The centred second moment from that lemma, now on \(d\)
coordinates, bounds the number of surviving generators by
\(O(X^{d-1/5+o(1)})\) in total.

For \(n=0\), \(c_2=1\) is impossible since \(f(t)\ne0\). Discard the primes dividing any \(c_2-1\)
with \(c_2\ne1\) from the list. Their number is \(X^{o(1)}\)
by the height bound. The new place now contributes zero
to the sum in \eqref{eq:mass88}. The old unit estimate
and \eqref{eq:large88} bound \(h(z)\) independently of
\(X\), hence also \(h(t)\), even for \(t\) with new
denominators. Only finitely many tuples are then possible
since \(x=f(t)/(z-1)\) determines \(Z,V\). Avoid their
denominators outside \(T\). Both losses are negligible
compared with the supply of primes. Enumeration with the
finite list test following \eqref{eq:mass88} proves the
effective assertion.
\end{proof}

\begin{definition}\label{def:markers89}
Let \(U,V_0\subseteq\mathbb N\) be computably enumerable.
Call the two sequences of rational primes \(r_i,s_i\)
below markers. An introduced \(r_i\) is active until
\(i\) appears in the enumeration of \(U\). Use \(V_0\)
in the same way for \(s_i\). Let \(F_i\) be the unique
subfield of degree \(l\) in \(\Q(\zeta_{r_i})\).
The corresponding extensions over \(K\) are
\(KF_i\) and \(K(\sqrt{s_i})\), respectively.
\end{definition}

At stage \(i\), introduce \(r_i,s_i\), in this order,
larger than every previous marker and inverted norm.
Both are outside the divisors of \(\Delta\), split completely
in \(K\), are one modulo \(8l\), and make every old inverted
norm a \(2l\)-th power in the residue field of the rational
prime. These requirements are met by complete splitting
in a finite normal closure containing \(K,\zeta_{8l}\)
and \(2l\)-th roots of the old norms. Impose also the lower
bound used below for finite fields. Choose by search.
Never invert any place above a marker. At a new inverted
prime require trivial Frobenius in every active extension.
For a rational prime norm \(P\) this means that \(P\)
is an \(l\)-th power modulo each active \(r_i\) and a
square modulo each active \(s_i\), by cyclotomic reciprocity.
Thus a permanently active marker imposes its condition on
every inverted prime, including those chosen before its
introduction.

\begin{lemma}\label{lem:markercubic89}
The construction in Theorem~\ref{th:cubic88} still works
with these restrictions and with any finite number of
applications of Lemma~\ref{lem:oneprime89} at each stage
respecting the restrictions.
\end{lemma}
\begin{proof}
At a place over an active marker \(p\) the residue field is
\(\F_p\). The denominator \(d_0\) of the current distance
in \eqref{eq:triple88} is a \(2l\)-th power of an integral
element by the choice of \(D\) and the orders of \(g(t)\).
It is a unit here. Take \(Q\equiv1\bmod p\) at all the
places over \(p\). When \(f(t)\) vanishes on reduction
the old congruence gives \(A\equiv1\) at this place.
Otherwise, for \(h=l\) or \(2\) as appropriate, choose
nonzero residues \(u,v\) with
\[
                      v^h-u^h=f(t),\qquad A\equiv u^h .
\]
The smooth projective Fermat curve has genus
\((h-1)(h-2)/2\) and at most \(3h\) excluded points.
Take all markers large enough that
\(p+1-(h-1)(h-2)\sqrt p>3h\) for both choices.
The values of all three prime forms are nonzero \(h\)-th
powers at every component, so their rational norms are
\(h\)-th powers. These constraints are compatible with
the higher congruences at divisors of the distance.

The extra lattice cosets are fixed for this application
of Kai's theorem. They preserve local admissibility and
leave the upper bounds for exceptional tuples unchanged.
Take the prime norms larger than all current markers.
For an auxiliary prime, apply Lemma~\ref{lem:oneprime89}
in the compositum with the active fields whenever the
class is compatible. The additional primes introduce
no points. At every addition impose both growth cutoffs
from Theorem~\ref{th:units88}. The original enumeration of
requests is still fair, even for tuples using these extra
primes. Each stage terminates by finite searches comparing
the complete lists. This proves the assertion.
\end{proof}

\subsection{Prescribing the complexity in ranks two and three}

For the auxiliary primes run through all pairs \((E,C)\)
from Definition~\ref{def:rank89}, each infinitely often,
one pair per stage. Test whether there is an automorphism
of the compositum of \(EH\) and the active fields restricting
to \(C\) on \(E\), to \(\sigma\) on \(H\) and to the identity
on the active fields. If so, use its conjugacy class in
Lemma~\ref{lem:oneprime89} and adjoin one prime. Otherwise
pass on. No oracle is used. Membership in \(S\) is decidable
by running stages until the stage number exceeds the norm
in question.

\begin{lemma}\label{lem:profile89}
For the resulting \(S\), the test \(\Phi_S(E,C)\) is a
positive truth table in \(U\oplus V_0\). An affirmative
test gives infinitely many such primes. For every
\(a\in K^\times\), \(\mathcal N_S(a)\) is either constant
or a disjunction of a computable finite list of membership
queries to \(V_0\).
\end{lemma}
\begin{proof}
List the markers dividing the absolute discriminant of
\(EH\) by running the construction until the marker
sequence exceeds its largest prime divisor, using one
if the list of divisors is empty. Each marker field has
prime degree and is totally ramified at the places of
\(K\) over its own marker, since this marker splits
completely in \(K\). All other marker fields and \(H\)
are unramified there. Therefore any unlisted field meets
the compositum of \(EH\) and any finite set of other
marker fields in \(K\). It places no further restriction
on the test.

In the finite compositum with the listed fields, run
through the automorphisms restricting to \(C,\sigma\).
For each take the conjunction of the assertions that
the indices of its nonidentity marker restrictions belong
to the respective enumerated sets. Take their disjunction.
An inverted prime unramified in \(E\) supplies such an
automorphism, by the permanent restrictions. Conversely
a true conjunction eventually has all its required entries
enumerated. Every subsequent visit to the pair then
succeeds, extending the automorphism trivially at all
unlisted active fields. This proves the first claim.

For \(E=K(\sqrt a)\), handle the split case and inverted
ramified places directly. Otherwise ask for the nonidentity
class. Over \(H\) the \(l\)-extensions have odd degree
and are independent of the quadratic fields. If \(E\)
is not contained in \(H\) times the listed quadratic
fields, the required action is possible with every marker
fixed. If it is contained, the defining character on this
direct product is the product of a character \(\chi\)
of order dividing two on \(\operatorname{Gal}(H/K)\)
and the sign characters at a subset \(J\) of the listed
\(s_i\). For \(\chi(\sigma)=-1\) the test succeeds already.
Otherwise it succeeds exactly when \(J\cap V_0\ne\varnothing\).
All character operations are in finite groups.
\end{proof}

\begin{theorem}\label{th:threshold89}
Fix any number field \(K\), sparsity bound \(b\) as in
Theorem~\ref{th:units88} and computably enumerable sets
\(U,V_0\). There is one infinite recursive support \(S\)
with all the conclusions of Theorem~\ref{th:cubic88}
and the following additional properties.
\begin{enumerate}
\item \(Q_2(B_S)\) and \(Q(B_S)\) both have Turing degree
\(\deg_T(U\oplus V_0)\). Both admit positive truth tables
in the join. Finite conjunctions of membership questions
in the join reduce to one split binary equation.
\item \(Q_3(B_S)\) is many-one equivalent to the problem
of evaluating finite disjunctions of membership questions
to \(V_0\), allowing the truth constants. The lower bound
uses smooth affine ternary quadrics with a \(K\)-point.
\item All other ranks are jointly decidable. In particular
with \(U=V_0=\varnothing\), every quadratic equation in
arbitrarily many variables is decidable, whereas a fixed
family of plane cubics with integer coefficients represents
every computably enumerable predicate with exact counts
as in \eqref{eq:count88}.
\end{enumerate}
The lower bounds use \(\mathcal O_K\)-coefficients. For odd
\([K:\Q]\) they also hold with integer coefficients. For
every degree the binary lower bound for \(U\) alone uses
integer coefficients.
\end{theorem}

\begin{proof}
Use Lemmas~\ref{lem:markercubic89} and~\ref{lem:profile89}.
All the upper bounds follow from Proposition~\ref{prop:quad89}.
For the binary lower bound take a finite list of distinct
markers and let \(m\) be their product. Choose
\(a,b'\in\mathcal O_K\), inverse modulo \(m\), so the
field norm of \(a\) is a non-\(l\)-th power at each listed
\(r_i\) and a nonsquare at each listed \(s_i\).
One can prescribe a residue in one component and ones
in the others. At \(r_i\) a rational non-\(l\)-th power
also works because \(l>d\). At \(s_i\) a rational
nonsquare works in odd degree. Use the equation
\begin{equation}\label{eq:binary89}
                 (a+m X)(b'+m Y)=1 .
\end{equation}
Its first factor would be a unit with field norm a signed
product of powers of inverted norms. The sign is an allowed
power at every marker. At any permanently active listed
marker this contradicts the chosen residue.

If every requested index enters, prescribe a totally
positive generator congruent to \(a\bmod m\) and to
\(\gamma\bmod\Delta\) by the narrow ray class for
\(m\Delta\). This class exists by the Chinese remainder
theorem and positivity by adding a large positive multiple
of the modulus. All other marker fields are independent
of this ray field by ramification. The construction thus
inverts a prime with such a generator \(\pi\), by the
proof of Lemma~\ref{lem:profile89}. Use \(\pi,\pi^{-1}\)
for the two factors. This proves the conjunction reduction,
with the empty conjunction represented by \(XY=1\).

For a nonempty finite set \(J\) take \(D_*=\prod_{i\in J}s_i\).
The same independence shows that
\[
             \mathcal N_S(D_*)\quad\Longleftrightarrow\quad
                           J\cap V_0\ne\varnothing .
\]
Use the form \(x^2+y^2-D_*z^2=1\) with reference
\(e=(1,0,0)\). Specify residues modulo \(D_*\) as follows.
At one place above one selected factor choose \(u\) such
that \(1+u^2\) is a nonsquare, and require
\[
       (x,y,z)\equiv
       \left(\frac{1-u^2}{1+u^2},\frac{2u}{1+u^2},0\right).
\]
Such \(u\) exists since the sum of the quadratic characters
of \(1+u^2\) is \(-1\), by counting factorizations of
\(v^2-u^2=1\). At all remaining divisors use \(e\).
These are smooth residue points and lift. Substitute the
three chosen lifts plus \(D_*\) times three variables.
At primes over \(D_*\) the sign of the conjugator \(e+w\)
is that of \(2(1+x)\) against \(D_*\), since its norm is
\(-D_*\,2(1+x)\) and \((-D_*,D_*)_v=1\).
At the selected place \(2(1+x)\equiv4/(1+u^2)\)
is a nonsquare unit and \(D_*\) has valuation one.
The sign there is negative and all other forced signs
are positive. At dyadic and real places \(D_*\) is a
square since each \(s_i\equiv1\bmod8\) and is positive.
Elsewhere outside \(S\) the reference point is available
and integral signs are positive. Thus the criterion in
Proposition~\ref{prop:quad89} gives exactly the desired
disjunction. In odd degree impose the exceptional residue
at all \(d\) places above the selected rational prime,
keeping the product negative and the coefficients rational
integers. The constant cases use the equations
\(x^2+y^2+z^2=1\) and \(4(x^2+y^2+z^2)=1\), the latter
impossible at the noninverted dyadic places. Both have
a \(K\)-point. This proves the theorem.
\end{proof}

\begin{example}\label{ex:threshold89}
As a local illustration take \(l=5\), a split residue field
of size \(241\) for the first kind of marker and one of size
\(401\) for the second. These are sample moduli, with no
claim about the actual primes found by the search.
At \(241\), the residue \(3\) is a non-fifth power, with
inverse \(161\). Thus the factor \(3+241X\) in the rational
case would require the release of that marker.
At \(401\) take \(u=4\). The value \(17\) is a nonsquare,
and \((-15/17,8/17)\equiv(235,142)\).
Indeed \(235^2+142^2=75389=188\cdot401+1\).
The unit \(2(1+235)\equiv71\) has negative quadratic
character, giving the required negative sign.
The script \path{verification89/units89.py} checks the
residues, the difference sets of powers and finite instances
of the two logical reductions.
\end{example}

\begin{corollary}\label{cor:minimum89}
In every number field there is a recursive ring \(B_S\)
as in Theorem~\ref{th:cubic88} on which the least degree
of an undecidable single-equation problem is three and
the least number of variables is two. The same family
attains both minima. This holds already with integer
coefficients and without any restriction on the number
of solutions of competing equations.
\end{corollary}
\begin{proof}
Take the empty enumerations in Theorem~\ref{th:threshold89}.
Univariate equations of arbitrary degree are decidable by
factorisation over \(K\) and membership in \(B_S\). For
the upper bound take a program printing just zero if its
input is an integer in the halting set, and nothing otherwise.
The cubic is of degree three in its two witnesses for every
specialised input since \(f(t)\ne0\). Its coefficients
at the integral codes are rational integers.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}